\documentclass[12pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\Z}{\mathbb Z}
\hypersetup{
  pdftitle={Lucas numbers that are differences of consecutive cubes},
  pdfauthor={Jon Grantham}
}

\title{Lucas numbers that are differences of consecutive cubes}
\author{Jon Grantham\\[0.4em]
  \normalsize Institute for Defense Analyses/Center for Computing Sciences, Bowie, Maryland\\
  \normalsize \href{mailto:grantham@super.org}{\texttt{grantham@super.org}}}
\date{December 1, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that the only Lucas numbers that are differences of consecutive
cubes are $1$, $7$, and $3571$. This answers a question of Flammenkamp
recorded in D26 of the third edition of Guy's
\emph{Unsolved Problems in Number Theory} (UPINT).
The Lucas--Fibonacci identity and rational parametrizations reduce the
problem to three conics. Bounds on the scaling denominators give 100
cases, of which congruences rule out 84. The remaining 16 cases involve
14 distinct quartic Thue equations. We solve these equations using
PARI/GP.
\end{abstract}

\section{Introduction}\label{sec:introduction}
Write
\[
L_0=2,\qquad L_1=1,\qquad L_{n+2}=L_{n+1}+L_n\quad(n\geq0)
\]
for the Lucas numbers.

Flammenkamp asks whether the only three Lucas numbers which are differences of consecutive cubes are $L_1=1^3-0^3$, $L_4=2^3-1^3$, and $L_{17}=35^3-34^3$. Guy records this question in D26 of the third edition of \emph{Unsolved Problems in Number Theory} \cite[p.\ 303]{G04}. Put another way, the question is whether the intersection between the Lucas numbers \cite{OEIS32} and the centered hexagonal numbers \cite{OEIS3215} equals $\{1,7,3571\}$.

\begin{theorem}\label{thm:classification}
\[
\bigl\{(n,x)\in\Z_{\geq0}^{2}:L_n=(x+1)^3-x^3\bigr\}
=\bigl\{(1,0),(4,1),(17,34)\bigr\}.
\]
\end{theorem}

The cube difference $3x^2+3x+1$ is invariant under $x\mapsto-x-1$.
This map pairs each negative integer with a nonnegative integer.
For $n\geq0$, the solutions with $x<0$ are therefore
$(1,-1),(4,-2),(17,-35)$.

The proof first uses the Lucas--Fibonacci identity to turn the equation into two quadratic conditions. Rational parametrizations and congruences reduce their integer points to three conics. Explicit maps cover the rational points on each conic, while integer B\'ezout identities bound the denominators needed to obtain primitive integer points. The remaining condition becomes a finite collection of quartic Thue equations, each of the form $f(m,r)=k$ for an irreducible homogeneous quartic $f$. Congruences remove cases that cannot yield primitive points at the required scale. The proof uses the completeness of the PARI/GP enumeration for the surviving cases in Section~\ref{sec:thue} and requires no bound on the Lucas index.

Tengely \cite[Theorem~4.1, pp.~16--20]{T99} gave a general method for
equations that include the system considered here. Alekseyev
and Tengely \cite[Theorems~7--8]{AT14} gave finite quartic Thue reductions
for biquadratic curves and related systems. In particular,
\eqref{eq:system} below is an instance of their Theorem~8. Their gcd bound
\cite[Theorem~2 and Remark~3]{AT14} also gives the method used below to
bound the scaling denominators.

\section{Reduction to three conics}\label{sec:conics}
Let $F_n$ be the Fibonacci sequence \cite{OEIS45} defined by $F_0=0$, $F_1=1$, and $F_{n+2}=F_{n+1}+F_n$.
We have the identity $L_n^2-5F_n^2=4(-1)^n$. Further, if $L_n$ is the difference of consecutive cubes, we have $L_n=3x^2+3x+1$ for some integer $x$. For a solution in Theorem~\ref{thm:classification}, let $t=2x+1$, $z=L_n$, and $y=F_n$. Then $t,z>0$ and we have
\begin{equation}\label{eq:system}
4z=3t^2+1,\qquad z^2-5y^2\in\{4,-4\}.
\end{equation}

We will classify the integer triples in \eqref{eq:system} with $t,z>0$.
The first equation modulo $4$ makes $t$ odd.
Looking at the first equation modulo $8$, we see that $z$ must be odd. Using that in the second equation modulo $4$, we get that $y$ must be odd as well. In particular, $n=0$ is excluded
because $L_0=2$.

Consider the Pell equation $z^2-5y^2=4$. We can parameterize the rational solutions by intersecting the conic with a line with rational slope through $(2,0)$. Note that $z\neq 2$ for points that satisfy the other equation. Write the negative of the slope as $a/b=-y/(z-2)$ with $\gcd(a,b)=1$. Let $D=5a^2-b^2$. Then
\begin{equation}\label{eq:plusparam}
z=\frac{2(5a^2+b^2)}{D},\qquad y=-\frac{4ab}{D}.
\end{equation}
The denominator is nonzero since $5$ is not a rational square. We have $\gcd(D,a)=1$ and $\gcd(D,b)\mid5$. For $y$ to be integral, we must have $D\mid4ab$, so $D\mid4b$ and hence $D\mid20$. Because $z>0$, $D>0$.

If either $a$ or $b$ were even, $D$ would be odd, and thus $y$ would be even, which it is not. So we have $a$ and $b$ both odd, and $D\equiv 4\bmod 8$. Therefore, $D$ is $4$ or $20$. Substituting into the first equation of \eqref{eq:system} gives
\begin{equation}\label{eq:this}
35a^2+9b^2=3Dt^2.
\end{equation}
For $D=4$, we look at \eqref{eq:this} modulo $5$ and conclude $t^2\equiv 2b^2\pmod5$. Because $2$ is not a square modulo $5$, we have $5\mid b$ and $5\mid t$, so \eqref{eq:this} gives $5\mid a$, which contradicts $\gcd(a,b)=1$.

For $D=20$, we substitute $w=t$ and get the following conic.

\begin{equation}\tag{$C_1$}\label{eq:C1}
35a^2+9b^2=60w^2.
\end{equation}

Now consider the case where $z^2-5y^2=-4$. We parameterize the solutions where $z\neq 1$ with $a/b=(y-1)/(z-1)$ in lowest terms. Once again, let $D=5a^2-b^2$. Then we have
\begin{equation}\label{eq:minusparam}
z=\frac{5a^2-10ab+b^2}{D},\qquad y=\frac{-5a^2+2ab-b^2}{D}.
\end{equation}
The formulas also represent both points with $z=1$. The pairs
$(a,b)=(1,0)$ and $(1,5)$ give $y=-1$ and $y=1$, respectively.

We have that $y+z=-8ab/D$, an integer. So $D\mid8ab$. As above, $\gcd(D,a)=1$ and $\gcd(D,b)\mid5$, so $D\mid8b$ and hence $D\mid40$.

Because $\gcd(a,b)=1$, $D$ is odd or $D\equiv 4\bmod 8$, so $D\in\{\pm 1, \pm 4, \pm 5, \pm 20\}$.

If we substitute our parameterization of $z$ into the first equation of \eqref{eq:system}, we get
$5(3a^2-8ab+b^2)=3Dt^2$. If $5\nmid D$, then $5\mid t$, which forces $3a^2-8ab+b^2\equiv 0\bmod 5$. Checking all possible values shows $a\equiv b\equiv 0\bmod 5$, a contradiction.

Thus $D\in\{\pm 5, \pm 20\}$. If $|D|=5$, let $w=t$, and if $|D|=20$, let $w=2t$. That gives the following two additional conics.
\begin{align}
15a^2-40ab+5b^2&=15w^2,
&&D\in\{5,20\},\tag{$C_2$}\label{eq:C2}\\
15a^2-40ab+5b^2&=-15w^2,
&&D\in\{-5,-20\}.\tag{$C_3$}\label{eq:C3}
\end{align}

\section{Parametrization and denominator bound}\label{sec:parameters}

Each of the three conics has rational points. We parametrize all of them by mapping the projective conic $u_1u_3=u_2^2$ onto each $(C_j)$. When $u_1\ne0$, a rational point on this conic has projective coordinates
$[1:u_2/u_1:(u_2/u_1)^2]$. Writing $u_2/u_1=r/m$ in lowest terms gives the
representative $(m^2,mr,r^2)$. The point with $u_1=0$ has representative
$(0,0,1)$, corresponding to $(m,r)=(0,1)$. The following matrices specify
the maps.

For $j=1,2,3$, let $(A_j,B_j,W_j)^{\mathsf T}=S_j(m^2,mr,r^2)^{\mathsf T}$
for these coprime integers $m,r$, with
\[
\begin{aligned}
S_1&=\begin{pmatrix}180&360&177\\-300&-720&-425\\-180&-390&-213\end{pmatrix},&
S_2&=\begin{pmatrix}-3&0&1\\0&6&8\\3&8&1\end{pmatrix},&
S_3&=\begin{pmatrix}-7&18&-12\\-53&138&-90\\-2&-2&6\end{pmatrix}.
\end{aligned}
\]
Let $M_j$ be the symmetric matrix of the left side minus the right side of $(C_j)$, in variables $(a,b,w)$. Thus
\[
M_1=\operatorname{diag}(35,9,-60),\quad
M_2=\begin{pmatrix}15&-20&0\\-20&5&0\\0&0&-15\end{pmatrix},\quad
M_3=\begin{pmatrix}15&-20&0\\-20&5&0\\0&0&15\end{pmatrix}.
\]
Writing $J=\begin{pmatrix}0&0&1\\0&-2&0\\1&0&0\end{pmatrix}$, direct multiplication gives
\begin{equation}\label{eq:maps}
\begin{gathered}
S_j^{\mathsf T}M_jS_j=h_jJ,\qquad
(h_1,h_2,h_3)=(-37800,390,-390),\\
(\det S_1,\det S_2,\det S_3)=(75600,156,-156).
\end{gathered}
\end{equation}
Each $S_j$ therefore gives an invertible rational projective map from the conic $u_1u_3=u_2^2$ to $(C_j)$. For a point $(a,b,w)$ obtained in Section~\ref{sec:conics}, the pair
$(a,b)$ is primitive. The inverse map gives a pair $m,r$ for which
$(a,b,w)$ is proportional to $(A_j,B_j,W_j)$. With
$q=\gcd(A_j,B_j)>0$, the pair $(A_j/q,B_j/q)$ is primitive on the same
line as $(a,b)$, so
\[
(a,b)=\pm(A_j/q,B_j/q).
\]
The fractions in \eqref{eq:plusparam} and \eqref{eq:minusparam} are
invariant under this simultaneous sign change.

\begin{samepage}
The denominator $q$ is bounded by six integer identities. Set
\[
K_j=(mA_j,rA_j,mB_j,rB_j).
\]
In each row the vectors $u_j,v_j$ satisfy $u_j\cdot K_j=G_jm^3$ and
$v_j\cdot K_j=G_jr^3$.
\begin{center}\small
\begin{tabular}{@{}c r l l@{}}
\toprule
$j$ & $G_j$ & $u_j$ & $v_j$\\\midrule
1&12600&$(23495,30175,14055,12567)$&$(-18000,-23700,-10800,-9900)$\\
2&78&$(-26,8,4,-1)$&$(0,-18,-9,12)$\\
3&78&$(-738,540,96,-72)$&$(106,-329,-14,43)$\\\bottomrule
\end{tabular}
\end{center}
Since $q$ divides each entry of $K_j$, it divides both $G_jm^3$ and
$G_jr^3$. As $\gcd(m,r)=1$, it follows that $q\mid G_j$.
\end{samepage}

\section{Finite Thue calculation}\label{sec:thue}

Define the homogeneous quartics
\begin{align*}
f_1(m,r)&=3600m^4+10800m^3r+9660m^2r^2+1260mr^3-1199r^4,\\
f_2(m,r)&=45m^4-66m^2r^2-96mr^3-59r^4,\\
f_3(m,r)&=641m^4-3342m^3r+6531m^2r^2-5670mr^3+1845r^4.
\end{align*}
Direct expansion gives $5A_j^2-B_j^2=c_jf_j$ with
$(c_1,c_2,c_3)=(20,1,-4)$. Since $q^2D=5A_j^2-B_j^2$, every
solution of \eqref{eq:system} yields an integer pair satisfying
\begin{equation}\label{eq:thue}
f_j(m,r)=Dq^2/c_j,\qquad q\mid G_j,\quad q>0.
\end{equation}
The table lists the possible $j,D,q$ with integral right-hand side.
For $j=3$ and $D=-5$, this requires $q$ to be even.
\begin{center}
\begin{tabular}{@{}c c l r@{}}\toprule
$j$&$D$&candidate $q$&cases\\\midrule
1&$20$&all positive divisors of $12600$&72\\
2&$5$&all positive divisors of $78$&8\\
2&$20$&all positive divisors of $78$&8\\
3&$-5$&even positive divisors of $78$&4\\
3&$-20$&all positive divisors of $78$&8\\\bottomrule
\end{tabular}
\end{center}

The table gives 100 cases and 92 distinct Thue equations.
For each $s\mid39$ with $s>0$, the pairs $(D,q)=(5,2s),(20,s)$
give the same right-hand side for $j=2$, as do $(-5,2s),(-20,s)$
for $j=3$. Each case retains its own $D$ and $q$ for filtering.

\begin{samepage}
\begin{lemma}\label{lem:congruences}
A solution of \eqref{eq:thue} with $\gcd(m,r)=1$ and
$\gcd(A_j,B_j)=q$ has $q$ among the entries for its $j,D$ below.
\begin{center}
\begin{tabular}{@{}c c l@{}}\toprule
$j$&$D$&surviving $q$\\\midrule
1&$20$&$1,4,15,21,35,60,84,140$\\
2&$5$&$3,39$\\
2&$20$&$6,78$\\
3&$-5$&$2,26$\\
3&$-20$&$1,13$\\\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\end{samepage}

\begin{proof}
For each $p\in\{2,3,5,7,13\}$, write $q=p^v u$ with $p\nmid u$.
Work modulo $p^e$, where $e$ is the exponent of $p$ in $G_j$ plus
$4,3,2,2,2$, respectively. In particular, $e>v$. A permissible pair
$(m,r)$ has a unit coordinate modulo $p^e$. Also, $p^v$ divides both
$A_j$ and $B_j$, and at least one quotient is a unit. Since
$5A_j^2-B_j^2=Dq^2$, the necessary residue test is
\begin{equation}\label{eq:residue}
5(A_j/p^v)^2-(B_j/p^v)^2\equiv D u^2\pmod{p^{e-v}}.
\end{equation}
These conditions depend only on $(m,r)$ modulo $p^e$.
For instance, when $j=2$, $D=5$ and $q=1$, reduction modulo $3$
gives $5A_2^2-B_2^2\equiv r^4$, which cannot be $5\bmod 3$.

To enumerate the residues, take representatives $(m,1)$ and $(1,r)$
with $p\mid r$ in the second chart. Every pair with a unit coordinate
is a unit multiple of one of these representatives. Multiplying a
representative by a unit preserves the common valuation of $A_j,B_j$
and multiplies the expression in \eqref{eq:residue} by a unit fourth
power. For each case the companion script \texttt{check\_congruences.py}
enumerates these representatives with common valuation $v$ and tests
whether their values, multiplied by unit fourth powers, include
$D u^2\bmod p^{e-v}$. The cases that pass at every prime are those in
the table.
\end{proof}

The congruences leave 16 cases covering 14 distinct Thue equations.

The three quartics $f_j(m,1)$ are irreducible over $\mathbb Q$.
The reductions of $f_2(m,1)$ and $f_3(m,1)$ modulo $7$ have degree four
and no factor of degree one or two. The reduction of $f_1(m,1)$ modulo
$13$ has degree four and no root, which excludes rational roots.
By Gauss's lemma a remaining factorization would have the form
$(am^2+bm+c)(dm^2+em+g)$ with integer coefficients, $a,d>0$,
$ad=3600$, and $cg=-1199$. For each such choice of $a,d,c,g$, the
cubic and linear coefficients determine $b,e$ uniquely, since
$dc-ag\ne0$. The six choices with integral $b,e$ all fail the quadratic
coefficient test.

We ran PARI/GP 2.11.4 \cite{PARI} on all 100 cases. In total, it
returned 77 empty lists and 58 pairs.

For each $j$, we first called
\texttt{thueinit}$(f_j(m,1),1)$, then used the two-argument form of
\texttt{thue} with the resulting initialization and each prescribed
right-hand side. With flag $1$, the PARI/GP documentation states that
each call returns all integer solutions. Among the 16 surviving cases,
only $(j,D,q)=(1,20,15),(1,20,21)$ have empty
lists. The proof uses the exhaustiveness of all 16 surviving lists,
including those two empty lists, which relies on the correctness of
PARI/GP's Thue implementation.

\begin{samepage}
\begin{proposition}\label{prop:thue}
The integer solutions of \eqref{eq:system} with $z,t>0$ give exactly
\[
(z,|y|,t)=(1,1,1),(7,3,3),(3571,1597,69).
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:congruences}, every solution comes from a surviving
case. For each pair $(m,r)$ returned in these cases with $\gcd(m,r)=1$,
we divide $A_j,B_j$
by $q$ to obtain $a,b$. We keep integer primitive pairs with
$5a^2-b^2=D$. We then use \eqref{eq:plusparam} for $j=1$ and
\eqref{eq:minusparam} for $j=2,3$, requiring integer $z,y$ with $z>0$
and the corresponding Pell equation. Finally $(4z-1)/3$ must be the
square of a positive odd integer $t$. The simultaneous sign invariance
and the derivation of \eqref{eq:thue} ensure that these tests include
every solution of \eqref{eq:system}. The tests give precisely the listed
triples, each of which satisfies \eqref{eq:system}.

The repository at \url{https://github.com/31and8191/D26}
contains the PARI/GP program, the transcript of all 100 Thue calls,
Python verification scripts, replay instructions, and file checksums.
The exact Python checks verify the congruence table, irreducibility,
the algebraic identities, coverage of the indexed right-hand sides, every reported
pair, and the arithmetic filter. The receipt checker compares the
output with the original transcript and checks the process exit record.
\end{proof}
\end{samepage}

\section{Return to the Lucas indices}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
Every original solution yields a triple in Proposition~\ref{prop:thue}. The proposition leaves $z=1,7,3571$ and $t=1,3,69$. Direct recurrence gives $(L_1,F_1)=(1,1)$, $(L_4,F_4)=(7,3)$, and $(L_{17},F_{17})=(3571,1597)$. Since $L_n$ is strictly increasing for $n\geq1$, these are the only possible indices. The corresponding $x=(t-1)/2$ are $0,1,34$; direct substitution verifies all three solutions.
\end{proof}

\section*{AI disclosure}

OpenAI models used through Codex developed the explicit reduction to
three conics, the conic maps and divisor certificates, and the quartic
Thue computation, including its scripts. Google's Gemini developed a
separate elliptic-curve calculation in SageMath that corroborated the
classification. Anthropic's Claude Fable 5.2
checked the proof and computation and proposed the congruence sieve.
Codex checked the sieve independently, audited the argument and
computation, and drafted substantial parts of the exposition.
Jon Grantham selected the problem and wrote the core prose
of the three-conic reduction. This manuscript combines that prose with
AI-generated exposition and editorial revisions.

\end{document}